\documentclass[11pt,reqno]{amsart}
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=15\fi
\usepackage[T1]{fontenc}
\usepackage{lmodern,amssymb}
\usepackage[expansion=false]{microtype}
\usepackage[a4paper,textwidth=151mm,textheight=229mm,centering,headheight=14pt,headsep=16pt]{geometry}
\usepackage{xcolor}
\definecolor{linkink}{RGB}{28,65,94}
\usepackage[colorlinks=true,linkcolor=linkink,citecolor=linkink,urlcolor=linkink]{hyperref}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}
\numberwithin{equation}{section}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\R}{\mathbb R}
\newcommand{\C}{\mathbb C}
\newcommand{\CP}{\mathbb{CP}}
\newcommand{\RP}{\mathbb{RP}}
\newcommand{\opp}{\overline{\mathbb{CP}}{}^2}
\newcommand{\Diff}{\operatorname{Diff}}
\newcommand{\Spinc}{\operatorname{Spin}^{c}}
\newcommand{\SW}{\operatorname{SW}}
\newcommand{\id}{\mathrm{id}}
\newcommand{\im}{\operatorname{im}}
\newcommand{\pr}{\operatorname{pr}}
\newcommand{\frs}{\mathfrak s}
\newcommand{\cD}{\mathcal D}
\newcommand{\cL}{\mathcal L}
\newcommand{\cA}{\mathcal A}
\newcommand{\cF}{\mathcal F}
\newcommand{\arx}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\title[Rational homological instability in dimension four]{Rational homological instability for\\ diffeomorphism groups of four-manifolds}
\author[Renxun Huang]{\NoCaseChange{Contributed by Renxun Huang}}
\date{}
\hypersetup{pdftitle={Rational homological instability for diffeomorphism groups of four-manifolds},
  pdfauthor={Renxun Huang},pdfcreator={},pdfproducer={},bookmarksnumbered=true,
  bookmarksopen=true,bookmarksopenlevel=1,pdfdisplaydoctitle=true}
\begin{document}

\begin{abstract}
We prove that stabilization by $S^2\times S^2$ fails to give rational
homological stability in degree four for classifying spaces of
boundary-fixing diffeomorphism groups of four-manifolds.
Starting with a punctured $\CP^2\#14\opp$, we find classes at
arbitrarily large stages that lie outside the image of the preceding
stabilization and vanish under the next one.
\end{abstract}

\maketitle

\section{Introduction}

Let $H=S^2\times S^2$ and let $X^\circ$ denote the complement of an
open ball in a closed oriented smooth four-manifold $X$. Put
\[
 B_n(X)=B\Diff_\partial\bigl((X\# nH)^\circ\bigr).
\]
We use the full group of smooth diffeomorphisms equal to the identity
on a boundary collar, with the $C^\infty$ topology. Attaching $H$
with two balls removed and extending diffeomorphisms by the identity
defines $s_n\colon B_n(X)\to B_{n+1}(X)$. Konno asks in
\cite[Problem 4.78]{K3} whether, for simply connected $X$ and fixed $k$,
the maps $(s_n)_*$ on $H_k(-;\Q)$ are isomorphisms for all sufficiently
large $n$.

\begin{theorem}\label{thm:main}
Let $R=\CP^2\#14\opp$ and write $B_n=B_n(R)$. For arbitrarily large
integers $a$ there exists $u\in H_4(B_a;\Q)$ such that
\[
 (s_a)_*u=0,\qquad
 u\notin\im\bigl((s_{a-1})_*\colon H_4(B_{a-1};\Q)\longrightarrow H_4(B_a;\Q)\bigr).
\]
In particular, injectivity and surjectivity each fail infinitely often.
\end{theorem}

Konno and Lin proved integral instability by constructing classes
of order two \cite[Theorem 1.2]{KL}. Konno subsequently produced
infinitely generated $2$-torsion subgroups \cite{Konno}.
Auckly and Ruberman detected free abelian subgroups for the identity
component and the Torelli group, and discussed the difficulty of passing
to the full group \cite[Theorem 1.1 and Remark 1.9]{AR}.
Here the difficulty comes from the action on the set of
$\Spinc$ structures and on homology orientations.
For comparison, the homotopy colimit theorem of Galatius and
Randal-Williams \cite[Theorem 1.5]{GRWII} describes stable homology.
Fu and Wu compute stable rational cohomology for block diffeomorphisms
of punctured connected sums of copies of $H$ \cite{FW}.
The classes in Theorem~\ref{thm:main} disappear in the colimit after
a single step.

\subsection{The detection argument}
For a closed simply connected $M$ with $b^+(M)\geq4$, we retain the
$\Spinc$ structure in the degree-two families Seiberg--Witten class.
On a trivializing open set the coefficients have basis indexed by
structures of expected dimension $-2$. Monodromy permutes this basis
and multiplies it by a common sign. Pairing equal basis vectors in
the cup square gives an ordinary rational class
\[
 \nu_M\in H^4(B\Diff_\partial(M^\circ);\Q).
\]
The neck-stretching argument of Konno and Lin makes this class vanish
on the image of stabilization. To detect it, we take a fibrewise
connected sum of a constant manifold $V$ with a family of
\[
 Y=2\CP^2\#15\opp\cong R\# H.
\]
The evaluation factors as a sum of squares of ordinary Seiberg--Witten
invariants of $V$ times a characteristic number of the moving family.
The latter is a sum over a generally infinite covering. Compact supports
allow us to compute that sum from a gluing formula on closed surfaces.

The choice of $Y$ comes from the following geometric result. Set
\[
 Q=2\CP^2\#14\opp,\qquad L=H^2(Q;\Z)\cong I_{2,14},
 \qquad L_0=\{x\in L:x^2\in 2\Z\}.
\]
In a family we use $L$, $L_0$ and the dual lattice $L_0^*$ for the
corresponding local systems. A positive plane is a rank-two subbundle
of $L\otimes\R$ on which the intersection form is positive definite.

\begin{theorem}\label{thm:geometry}
There is a smooth oriented $Q$-bundle over a closed oriented
four-manifold $B_0$ with an oriented positive plane $P$ satisfying
\begin{equation}\label{eq:geometry}
 \langle e(P)^2,[B_0]\rangle\ne0,\qquad
 P_b\not\perp u\quad\text{for all }b\in B_0,\quad
 u\in L_b,\quad u^2=-1.
\end{equation}
\end{theorem}

After blowing up a moving point we obtain the framed ball needed for
the connected sum. The relevant walls on the blown-up family come from
two different norms in $L_0^*$. We construct a single Borcherds product
whose zeros account for both sets of walls. Its poles correspond to
integral vectors of square $-1$, precisely the walls excluded
by \eqref{eq:geometry}.

Sections~\ref{sec:square}--\ref{sec:main} prove Theorem~\ref{thm:main}
from Theorem~\ref{thm:geometry}. In Sections~\ref{sec:real}--\ref{sec:frames}
we construct the family in Theorem~\ref{thm:geometry} by taking real
quotients of elliptic surfaces. Real parts of holomorphic two-forms
give the plane. The base starts as $\CP^2$, where its Euler square is
easy to compute. To resolve the singular members we change this base
by a rational homology equivalence. The exclusion of the walls then
follows from the pairing of reducible elliptic fibres by conjugation.

\subsection*{AI disclosure}
This document was fully generated using ChatGPT.
I claim no credit for the results. I decided to make the document public because
it may be of interest to others, and because not everyone has access to the same
models. Anyone interested in working through the details and writing an
exposition is welcome to do so.

\section{The diagonal square of the families invariant}\label{sec:square}

All cohomology groups have rational coefficients unless indicated
otherwise. Write $\mathcal B(M)=B\Diff_\partial(M^\circ)$. For a
closed oriented simply connected four-manifold $M$ let
\[
 d_M(\frs)=\frac{c_1(\frs)^2-2\chi(M)-3\sigma(M)}{4},
 \qquad
 S_2(M)=\{\frs\in\Spinc(M):d_M(\frs)=-2\}.
\]
We identify a $\Spinc$ structure with its characteristic first Chern
class when convenient. This is possible since $H^2(M;\Z)$ has no
$2$-torsion. Let $\varepsilon$ be the sign of the action on a homology
orientation, here an orientation of a maximal positive subspace.
Capping the boundary defines on $\mathcal B(M)$ the local system
\[
 A_M=\bigoplus_{\frs\in S_2(M)}\Q e_{\frs}\otimes\Q_\varepsilon.
\]
In an oriented trivialization, write
$D(e_{\frs},e_{\mathfrak t})=\delta_{\frs,\mathfrak t}$.
The two signs in this pairing cancel, so $D$ takes values in the
constant system.

\begin{proposition}\label{prop:square}
For $b^+(M)\geq4$ the families invariant with the $\Spinc$ labels
retained defines a class $\alpha_M\in H^2(\mathcal B(M);A_M)$.
Its diagonal square
\[
 \nu_M=D_*(\alpha_M\smile\alpha_M)\in H^4(\mathcal B(M))
\]
satisfies $s^*\nu_{N\#H}=0$ under stabilization
$s\colon\mathcal B(N)\to\mathcal B(N\#H)$ whenever $b^+(N)\geq3$.
\end{proposition}

\begin{proof}
We give the coefficient argument for the refinement described in
\cite[\S2.1]{KL}. Use the capped family and the cellular construction
of \cite[\S\S2.4--2.8]{KL} on a CW model of the base. The bound on
$b^+$ permits the choices avoiding reducibles through dimension three.
Trivialize the label cover over each characteristic disk. On a two-cell
the relative counts for the individual structures form a vector of
finite support. Indeed, the compactness assertion of
\cite[Lemma 2.13]{KL} applies to the union of the moduli spaces over
that disk, and its projection to the discrete label set has finite
image.

Over a three-cell the relative virtual neighbourhood construction
applies separately to the open and closed pieces indexed by the
labels. The boundary identity in each piece gives the corresponding
coordinate of the cellular cocycle identity. On changing a frame we
transport the labels and the homology orientation, giving exactly
$A_M$. The same construction on the cells of a cylinder gives the
coboundary comparing two choices. Pullback of the relative counts,
with this transport on faces, gives naturality. This constructs
$\alpha_M$ even when infinitely many different labels occur on the
base, since the support condition is imposed on each cell.

For the vanishing, apply the proof of \cite[Theorem 2.33]{KL} to
the stabilized family over a finite subcomplex of the source.
Over the two-skeleton choose cylindrical-end perturbations on
the $N$ side and a constant such perturbation on the $H$ side.
The bounds $b^+(N)>2$ and $b^+(H)>0$ allow reducibles to be
excluded on the respective parameter spaces. For generic choices
the existence of limiting solutions on both sides would require
$d_N\geq-2$ and $d_H\geq0$. This contradicts
$d_N+d_H+1=-2$. In particular the neck-stretching argument works
before summing over the labels.

For clarity, the neck length can be chosen uniformly in the label
over this compact parameter space. With perturbations supported on
the cores and a positive scalar curvature cylinder, the integrated
Weitzenb\"ock estimate bounds the fourth power integral of the spinor
and hence the $L^2$ norm of the self-dual curvature independently of
the neck length. The fixed value of $c_1^2$ bounds the full curvature
in $L^2$. Pairing with closed two-forms supported on the two cores
and representing a cohomology basis bounds the label in each
trivialization. A sequence of solutions with neck lengths tending
to infinity would therefore have a subsequence with fixed labels
in a common chart. Cylindrical-end compactness would give the
excluded pair of limiting solutions.

It follows that the pulled-back cocycle with coefficients in
$s^*A_{N\#H}$ vanishes on this two-skeleton. Its square vanishes
on the finite subcomplex. Every rational four-cycle in a CW model
is supported on a finite subcomplex, so the ordinary class
$s^*\nu_{N\#H}$ vanishes by the universal coefficient theorem.
\end{proof}

\subsection{Products on a covering}
Let $p\colon C\to B$ be a covering of a compact manifold and write
$p_!\Q$ for the system of finitely supported functions on its fibres.
Lifting a finite triangulation of $B$ gives
\begin{equation}\label{eq:compact}
 H^*(B;p_!\Q)\cong H^*_c(C).
\end{equation}
A cochain has finite support upstairs exactly when its value on each
base simplex has finite support in the fibre. Lifting the front and
back faces of a simplex to the same sheet identifies the diagonal
pairing of cup products with the compactly supported cup product
followed by the trace $p_!\colon H_c^*(C)\to H^*(B)$.
For a family with oriented positive bundle, \eqref{eq:compact}
therefore identifies the pullback of $\nu_M$ with $p_!(\alpha^2)$,
where $\alpha$ corresponds to its labelled class.

\begin{lemma}\label{lem:support}
Let $j\colon H_c^*(C)\to H^*(C)$ forget supports. If
$x,y\in H_c^2(C)$ have $j(x)=j(y)$, then $x^2=y^2$ in $H_c^4(C)$.
\end{lemma}
\begin{proof}
The product of compactly supported classes $a,b$ is the module
product $a\smile j(b)$. This follows by taking relative cohomology
outside compact subsets and passing to the direct limit.
Consequently $(x+y)\smile(x-y)=0$.
\end{proof}

This lemma will let us determine the square by testing the ordinary
class on closed surfaces in $C$. Such tests alone need not determine
the compactly supported class itself.

\section{Connected sums and the trace of the walls}\label{sec:glue}

Let $\mathcal Y\to B$ be a smooth oriented family with fibre
$Y=2\CP^2\#15\opp$ over a closed oriented four-manifold.
Suppose that the family has a parametrized ball and that its real
cohomology bundle in degree two has an oriented positive plane $P$.
Any bundle of self-dual harmonic forms can be oriented compatibly
with $P$. Indeed, projection to $P$ gives an isomorphism on each
maximal positive subspace. Writing such subspaces as graphs of strict
contractions into $P^\perp$ gives a homotopy to $P$.

\subsection{The localized Euler class}
Let $p_0\colon C_0\to B$ be the cover of structures $q$ on $Y$ with
complex Dirac index zero. Since $\sigma(Y)=-13$, its labels have
$c_1(q)^2=-13$. Project the tautological label to $p_0^*P$, and pull
back the Thom class along this section. Its zero set is compact.
In fact, in a local marking the positive definite forms
\[
 \|c\|_{P_b}^2=2(\pr_{P_b}c)^2-c^2
\]
are uniformly equivalent on a compact parameter set. At a zero the
left side is $13$, so only finitely many lattice vectors occur on
each of finitely many compact charts. The same argument works for
a compact homotopy. We obtain a localized Euler class and its trace
\begin{equation}\label{eq:wall}
 W\in H_c^2(C_0),\qquad j(W)=p_0^*e(P),\qquad
 \tau=(p_0)_!W\in H^2(B).
\end{equation}
In particular $\tau$ can be computed with any positive plane in
the chosen orientation component. The projection formula gives
\begin{equation}\label{eq:projection}
 (p_0)_!(W^2)=(p_0)_!\bigl(W\smile p_0^*e(P)\bigr)=\tau\smile e(P).
\end{equation}

\begin{proposition}\label{prop:evaluation}
Let $V$ be a closed oriented simply connected four-manifold of
Seiberg--Witten simple type with $b^+(V)>1$. Use one of two disjoint
parametrized balls in $V$ to form the fibrewise connected sum with
$\mathcal Y$, retaining the other as a fixed ball. Let
$f\colon B\to\mathcal B(V\#Y)$ classify the resulting punctured
family. Then
\begin{equation}\label{eq:evaluation}
 f^*\nu_{V\#Y}
 =\left(\sum_{v:\,d_V(v)=0}\SW_V(v)^2\right)e(P)\smile\tau .
\end{equation}
\end{proposition}

\begin{proof}
Fix a homology orientation of $V$ and use $P$ to orient the other
summand. On the cover $p\colon C\to B$ of dimension $-2$ labels,
a label splits as $v\#q$, with $v$ constant on each component.
Write
\[
 r=\operatorname{ind}_{\C}D_{Y,q}
   =\frac{c_1(q)^2+13}{8}.
\]
Since $d_Y(q)=2r-3$ and
$d_{V\#Y}(v\#q)=d_V(v)+d_Y(q)+1$, the dimension condition is
\begin{equation}\label{eq:balance}
 d_V(v)=-2r.
\end{equation}
Let $\alpha\in H_c^2(C)$ correspond to $f^*\alpha_{V\#Y}$ under
\eqref{eq:compact}.

\smallskip
\noindent\emph{Restriction to a surface.}
Take a smooth map of a closed connected oriented surface $\Sigma$
to $C$. The resulting $Y$-family $\pi\colon E\to\Sigma$ has a
monodromy-invariant fibre label $q$. Its Chern class extends to
$c\in H^2(E;\Z)$ by the Serre spectral sequence, since
$H^1(Y;\Z)=0$ and $H^3(\Sigma;\Z)=0$. Subtract $\pi^*s^*c$ for
the centre section $s$ of the parametrized ball. Now $c$ vanishes
on the section. The reduction of $c$ modulo two differs from
$w_2(T_\pi E)$ by a class from $\Sigma$, since the two classes
agree on each fibre and $H^1(Y;\Z/2)=0$. The section detects
that difference and the framing makes it zero. Hence $c$ is the
determinant class of a vertical $\Spinc$ structure. On the ball
bundle it is isomorphic to the product structure, because its
determinant there is trivial and $H^2(\Sigma;\Z)$ has no
$2$-torsion. We may therefore glue it to the fixed structure $v$.

On $\Sigma$ the selected coordinate of $j(\alpha)$ is the signed
families count by \cite[Proposition 2.4]{KL}. The comparison in
\cite[Theorems 2.24 and 3.6]{BKComparison} identifies this count with
the cohomological families invariant. The positive bundle of the
connected sum has rank at least four. Its unit sphere bundle admits
a unique homotopy class of sections over a surface, by obstruction
theory on $\Sigma\times[0,1]$ relative to the ends. Thus we can use a
chamber given by a constant nonzero vector on the $V$ side.

\smallskip
\noindent\emph{The index calculation.}
Apply the connected sum formula of
\cite[Theorems 5.5 and 5.6]{Tomlin} with the moving $Y$ factor
first and the constant $V$ factor second. In the chosen chamber the
formula evaluates the invariant of $V$ on the equivariant degree
$\delta$ of the first monopole map. We recall the computation of this
degree to specify the contribution of every index.

Let $E'$ and $E''$ be the complex source and target bundles in a
finite-dimensional approximation for the first factor, of ranks
$m'$ and $m''$ with $m'-m''=r$. Write $x$ for the degree-two
generator of $H^*(BS^1)$. Restriction of the equivariant Thom identity
to the fixed part gives
\[
 \delta\, e_{S^1}(E')=e(P)\,e_{S^1}(E'')
 \qquad\text{in } H^*(\Sigma)[x]
\]
as in the derivation of \cite[(5.11)]{Tomlin}.
Here and below $P$ denotes its pullback. The equivariant Euler
polynomials are monic with lower coefficients of positive base
degree. They become invertible after inverting $x$, because the
positive-degree ideal is nilpotent. Multiplication by $e(P)$
annihilates that ideal on $\Sigma$. Hence
\[
 \delta=e(P)x^{-r}\qquad\text{in }H^*(\Sigma)[x,x^{-1}].
\]
The polynomial ring injects into this Laurent ring. If $r>0$,
the expression has no polynomial part, so $\delta=0$.
If $r<0$, the formula gives $e(P)\SW_V(v;U^{-r})$, with $U$
the point insertion of degree two. This vanishes by simple type
and \eqref{eq:balance}. For $r=0$ we get $\SW_V(v)e(P)$, also
given directly by \cite[Theorem 4.4]{BKGluing}.

\smallskip
\noindent\emph{Return to compact supports.}
The surface calculation determines $j(\alpha)$ on each component
of $C$, since closed oriented surfaces represent degree-two cycles
over $\Q$ up to multiples. This applies equally to a noncompact
cover. On the index-zero part, for each $v$ with $d_V(v)=0$ we
have one copy of $C_0$. Define $\beta$ there by $\SW_V(v)W$,
using the sign of the gluing orientation on each component, and
put $\beta=0$ on the other parts. The sign is constant on a
component because the determinant orientations are transported
with the label. Only finitely many $v$ have nonzero invariant,
and $W$ has compact support. Thus $\beta\in H_c^2(C)$ and
$j(\beta)=j(\alpha)$. Lemma~\ref{lem:support} implies
$\alpha^2=\beta^2$. Taking the trace removes all orientation signs
and \eqref{eq:projection} gives \eqref{eq:evaluation}.
\end{proof}

\section{A framed family and a Borcherds product}\label{sec:trace}

We now use Theorem~\ref{thm:geometry} to construct a family for
which both factors on the right of \eqref{eq:projection} can be
computed. We first arrange a fixed ball, keeping track of the
change in the lattice.

\begin{lemma}\label{lem:ball}
There is a smooth $Y$-bundle $\mathcal Y\to B$ over a closed
oriented four-manifold with a parametrized ball, an orthogonal
splitting $H^2(Y;\Z)=L\oplus\Z E$ of local systems with $E^2=-1$,
and an oriented positive plane $P$ in $L\otimes\R$ satisfying
\eqref{eq:geometry} over $B$.
\end{lemma}
\begin{proof}
Let $\mathcal Q\to B_0$ be the bundle of Theorem~\ref{thm:geometry}.
Pull it back to $\mathcal Q$ itself. The diagonal section has
normal bundle $N=T_{\mathrm{vert}}\mathcal Q$. Pull back again
to the bundle $F\to\mathcal Q$ of oriented two-planes in $N$.
Using the orthogonal complement gives a splitting
$N=L_1\oplus L_2$ into complex lines with $x=c_1(L_1)$ and
$y=c_1(L_2)$. Blow up the diagonal section in these complex
coordinates. The exceptional divisor has a section $[L_1]$ whose
normal bundle $N'$ is the sum of the tautological line and the
tangent to the projective line at $[L_1]$. Thus
\begin{align*}
 N'&\cong L_1\oplus\operatorname{Hom}(L_1,L_2),\\
 e(N')&=xy-x^2,\qquad p_1(N')=2x^2-2xy+y^2,\\
 e(N')+p_1(N')&=p_1(N)-e(N).
\end{align*}

Pass to the oriented orthonormal frame bundle $F'\to F$ of $N'$.
We claim that $H^4(B_0)\to H^4(F')$ is injective. We may work on
one connected component of $B_0$ with nonzero Euler square.
The first two pullbacks are injective by integration against the
vertical Euler classes, since $\chi(Q)=18$ and the oriented
Grassmannian fibre of $F$ has Euler characteristic four.
For $F'\to F$ the only possible differential into bidegree $(4,0)$
in the Serre spectral sequence is the transgression from
$H^3(SO(4))$. By naturality from the universal bundle its image
lies in the span of $e(N')$ and $p_1(N')$.

On the Grassmannian fibre we have $xy=0$ and $x^2+y^2=0$.
Moreover $x^2\ne0$, since the tangent bundle there is
$\operatorname{Hom}_{\R}(L_1,L_2)$, with Euler class up to sign
$(y-x)(y+x)=-2x^2$. Consequently a linear combination of $e(N')$
and $p_1(N')$ pulled back from $B_0$ must have equal coefficients.
Their sum comes from $\mathcal Q$, where its integral on a fibre is
\[
 \int_Q\bigl(p_1(TQ)-e(TQ)\bigr)=3\sigma(Q)-\chi(Q)=-54.
\]
Injectivity of $H^4(\mathcal Q)\to H^4(F)$ now forces the two
coefficients to vanish. This proves the claim.

A tubular neighbourhood of the framed section over $F'$ provides
a parametrized ball. Choose a rational four-cycle in $F'$ pairing
nontrivially with the pulled-back $e(P)^2$. By rational oriented
bordism a nonzero multiple is represented by a smooth map from a
closed oriented four-manifold $B$. Pull back along this map.
The old cohomology is orthogonal to the globally defined
exceptional class $E$, and the old plane retains both properties
in \eqref{eq:geometry}.
\end{proof}

\subsection{The three discriminant classes}
Use diagonal coordinates for $L=I_{2,14}$. The vector
$\eta_0=(1,\ldots,1)$ is characteristic of square $-12$.
The even sublattice $L_0$ has index two and
\[
 L_0^*=L\cup(\eta_0/2+L),\qquad A=L_0^*/L_0\cong(\Z/2)^2.
\]
Indeed, $\eta_0/2$ pairs integrally with $L_0$, and the two cosets
exhaust the dual by unimodularity. Denote the odd integral coset by
$v$ and the other two nonzero cosets by $s,t$, with
$s=\eta_0/2+L_0$ and $t=s+v$. The discriminant form
$u\mapsto u^2/2\bmod\Z$ takes value $1/2$ on all three.
In particular the halves of characteristic vectors are exactly
the elements of the two cosets $s,t$.

Let $\cD$ be one component of the domain of oriented positive planes
in $L\otimes\R$. For an oriented orthonormal frame $(a,b)$ write
$\ell=\C(a+ib)$. This identifies $\cD$ with a component of the
type IV domain. On a torsion-free finite-index subgroup $\Gamma$
of the discriminant kernel preserving $\cD$, write
$\lambda=c_1(\ell)$ for the class of the tautological weight-one
line on $\Gamma\backslash\cD$ \cite[\S2.2]{Ma}. For $\mu\in A$
and $m>0$ let $H(m,\mu)$ be the reduced divisor given by the
hyperplanes $u^\perp$ for $u\in L_0+\mu$ and $u^2=-2m$.
We count a hyperplane once for the pair $\{u,-u\}$.
These arrangements are locally finite by the positive definite
norm bound of Section~\ref{sec:glue}.

\begin{lemma}\label{lem:borch}
In $H^2(\Gamma\backslash\cD)$ one has
\begin{equation}\label{eq:borch}
 \sum_{\mu=s,t}\bigl([H(3/2,\mu)]+[H(1/2,\mu)]\bigr)
 -26[H(1/2,v)]=4096\lambda .
\end{equation}
\end{lemma}
\begin{proof}
We give an explicit input for the product theorem. In the basis
$e_0,e_v,e_s,e_t$ the Weil representation of $L_0$ has matrices
\[
 \rho(T)=\operatorname{diag}(1,-1,-1,-1),\qquad
 \rho(S)=-\frac12
 \begin{pmatrix}
 1&1&1&1\\1&1&-1&-1\\1&-1&1&-1\\1&-1&-1&1
 \end{pmatrix}.
\]
The positive definite lattice
$D_4=\{z\in\Z^4:\sum z_i\equiv0\bmod 2\}$ has the same
discriminant form and the same signature modulo eight. Its vector
of coset theta series $\Theta$ has weight two and type $\rho$
by Poisson summation. The three nonzero components agree by
triality. Explicitly, a sign change in one coordinate exchanges
the half-integral cosets, and the orthogonal matrix
$-\rho(S)$ on $\R^4$ preserves $D_4$ and takes the first coordinate
vector to $(1,1,1,1)/2$. Counting vectors of the first two norms
in each series gives, for $q=\exp(2\pi i z)$,
\[
 \Theta_0=1+24q+O(q^2),\qquad
 \Theta_\mu=8q^{1/2}+32q^{3/2}+O(q^{5/2})\quad(\mu\ne0).
\]

On the subspace $(a,b,b,b)$ put $J(a,b)=(-3b,a)$.
It anticommutes with both displayed matrices, while
$w=e_s+e_t-2e_v$ is a $(-1)$-eigenvector for both.
The twelfth power of the Dedekind eta function $\eta$ transforms
in weight six with character $-1$ on both generators. With the
normalized Eisenstein series $E_k$, put $\Delta=\eta^{24}$
and $j_{\rm mod}=E_4^3/\Delta$. It follows that
\begin{equation}\label{eq:input}
 F=\frac{2E_{10}}{3\eta^{12}\Delta}J\Theta
   +\frac{16E_4}{\Delta}\Theta
   +\frac{j_{\rm mod}-729}{3\eta^{12}}w
\end{equation}
is weakly holomorphic of weight $-6=1-14/2$ and type $\rho$.
The expansions needed for its nonpositive terms are
\begin{align*}
 E_{10}/(\eta^{12}\Delta)&=q^{-3/2}(1-228q+O(q^2)),\\
 E_4/\Delta&=q^{-1}+264+O(q),\\
 (j_{\rm mod}-729)/\eta^{12}&=q^{-3/2}(1+27q+O(q^2)).
\end{align*}
The zero components of the first two summands of \eqref{eq:input}
are $-16q^{-1}+3584$ and $16q^{-1}+4608$, respectively, up to
positive powers. Each nonzero component of their sum starts with
$\tfrac23q^{-3/2}-8q^{-1/2}$. Adding the last summand gives
\[
 F_{\leq0}=q^{-3/2}(e_s+e_t)
   +q^{-1/2}(e_s+e_t-26e_v)+8192e_0.
\]
These coefficients are integral, so the Borcherds lift
\cite[Theorem 13.3]{Borch} has weight $8192/2=4096$.
The order formula sums over positive multiples of a normal vector.
All squares in $L_0^*$ are integral, so vectors of squares $-1$
and $-3$ are primitive there. The two squares cannot occur on
the same rational line. Hence the divisor of the lift is exactly
the reduced combination on the left of \eqref{eq:borch}.
Its character defines a flat line bundle and contributes zero to
the rational first Chern class. This proves the formula on the
open quotient.
\end{proof}

\begin{proposition}\label{prop:trace}
For the family of Lemma~\ref{lem:ball}, in the convention
$\ell=\C(a+ib)$, the trace in \eqref{eq:wall} is
\[
 \tau=-2^{14}e(P).
\]
\end{proposition}
\begin{proof}
Pass to the finite cover of $B$ on which the monodromy of $L$
lies in $\Gamma$. The orientation of $P$ selects the component of
$\cD$, and the plane defines a map to $\Gamma\backslash\cD$.
Pairing with $\ell$ identifies $P$ with $\ell^*$ as an oriented
two-plane, since $xa+yb$ evaluates on $a+ib$ as $x+iy$.
Thus $\lambda$ pulls back to $-e(P)$. The same identification sends
projection of $u$ to the linear equation of its hyperplane with
the complex coorientation. One can check this pullback on closed
test surfaces by perturbing the planes to be transverse to the
locally finite collection of walls and to miss intersections of
distinct hyperplanes. The compact homotopy bound in
Section~\ref{sec:glue} shows that the trace is unchanged.

A characteristic class of index zero on $Y$ has the form $c+kE$
with $c$ characteristic in $L$, $k$ odd, and
\[
 c^2=k^2-13.
\]
For $k=\pm1$ the vector $c/2$ has square $-3$, and for $k=\pm3$
it has square $-1$. Both lie in the cosets $s,t$. For $|k|\geq5$
the square of $c$ is positive, so its projection cannot vanish.
Each reduced wall in the sum over $s,t$ in \eqref{eq:borch}
occurs four times, from the two signs of $c$ and the two signs of
$k$. All four orientations agree since $-\id_P$ preserves orientation.
The divisor $H(1/2,v)$ has empty pullback by \eqref{eq:geometry}.
It follows that $\tau=4\cdot4096(-e(P))$ on the cover.
Rational transfer proves the assertion on $B$.
\end{proof}

\section{Failure of stability}\label{sec:main}

\begin{proof}[Proof of Theorem~\ref{thm:main} assuming Theorem~\ref{thm:geometry}]
The elementary transformation of a ruled surface gives
$H\#\opp\cong\CP^2\#2\opp$, so $Y\cong R\#H$.
Fix the family of Lemma~\ref{lem:ball} once and for all. Removing
the interior of its parametrized ball gives a class
$w\in H_4(B_1)$ by pushing forward $[B]$.

Take the spin sequence of signature zero in
\cite[Theorem 5.1]{KL}, denoted by $V_i$. These simply connected
manifolds have $b^+(V_i)\to\infty$, are of Seiberg--Witten simple
type, and have nonzero mod-two half-total invariant in dimension
zero. In particular some ordinary integral invariant of each $V_i$
is odd. They dissolve after one stabilization. By spin and signature
zero, the definition of dissolution in \cite[Definition 3.9]{KL}
gives oriented diffeomorphisms
\[
 V_i\#H\cong a_iH,\qquad a_i=b^+(V_i)+1.
\]
Discard finitely many terms so that $b^+(V_i)>1$. Form the families
of Proposition~\ref{prop:evaluation}. Since
\[
 V_i\#Y\cong R\#(V_i\#H)\cong R\#a_iH,
\]
their classifying maps define $z_i\in H_4(B_{a_i})$.
For $\nu_i=\nu_{R\#a_iH}$, Propositions~\ref{prop:evaluation}
and~\ref{prop:trace} give
\begin{equation}\label{eq:nonzero}
 \langle\nu_i,z_i\rangle
 =-2^{14}\left(\sum_{v:\,d_{V_i}(v)=0}\SW_{V_i}(v)^2\right)
       \langle e(P)^2,[B]\rangle\ne0 .
\end{equation}

Write $S_{p,q}$ for the composite on homology from stage $p$
to stage $q$, with $S_{p,p}=\id$. Set
\[
 u_i=z_i-S_{1,a_i}(w).
\]
The outgoing stabilization can be performed at the reserved ball
in the constant summand $V_i$. It replaces that summand by
$V_i\#H$ with two parametrized balls, one for gluing and the other
for the outgoing boundary. The diffeomorphism to $a_iH$ can be
chosen to match both parametrizations. Indeed, the space of
ordered pairs of disjoint oriented parametrized balls in a connected
oriented four-manifold is path connected. Shrinking and linearizing
in charts reduces this to moving the two centres and their positive
frames. Apply isotopy extension to slightly enlarged balls so that
the resulting map also matches the collars. Thus the two
twice-punctured cobordisms are diffeomorphic relative to their ends.
Changing the final identification of a fibre acts by inner
conjugation on its diffeomorphism group and induces the identity
on homology. We conclude that
\[
 (s_{a_i})_*z_i=S_{1,a_i+1}(w),\qquad (s_{a_i})_*u_i=0.
\]

On the other hand $b^+(R\#(a_i-1)H)=a_i\geq3$. By
Proposition~\ref{prop:square}, $\nu_i$ annihilates the incoming
image, which contains $S_{1,a_i}(w)$. Hence
$\langle\nu_i,u_i\rangle=\langle\nu_i,z_i\rangle\ne0$.
This proves both assertions about $u_i$.
\end{proof}

\section{A family of real elliptic surfaces}\label{sec:real}

We turn to the proof of Theorem~\ref{thm:geometry}. Our starting
point is a family of real Weierstrass models with geometric genus
two. Its smooth members have two real holomorphic two-forms, and
these vary in a prescribed two-plane bundle. To keep this plane
through a singular member, we resolve conjugate singularities
simultaneously. We describe the change of parameters needed for the
resolutions in this section and compute its effect on homology in
Section~\ref{sec:base}.

\subsection{Singular members}
Let $S=\CP^2$ and take an oriented Euclidean two-plane bundle
$V\to S$ with $e(V)=h$, the positive generator of $H^2(S;\Z)$.
In the remainder of the paper $V$ denotes this vector bundle.
Write $q$ for the metric quadratic form. On the bundle of complex
lines $\mathbb P(V_{\C})$ put $\cL=\mathcal O(3)$. Real sections
\[
 a\in\Gamma(S,\operatorname{Sym}^{12}V^*),\qquad
 b\in\Gamma(S,\operatorname{Sym}^{18}V^*)
\]
give fibrewise holomorphic sections of $\cL^4,\cL^6$ and define
the projective Weierstrass equation
\begin{equation}\label{eq:weier}
 y^2z=x^3+axz^2+bz^3
\end{equation}
in the projective bundle of lines in
$\cL^2\oplus\cL^3\oplus\mathcal O$.
The coefficients depend smoothly on $S$. Choose them close to
$(-q^6,0)$ so that
\begin{equation}\label{eq:hyper}
 -4a^3-27b^2>0\qquad\text{on }\mathbb P(V).
\end{equation}
The sign is well defined in an even real tensor power.
We call this the hyperbolic condition. Each real elliptic fibre
is smooth with three real cubic roots and two real ovals.
Oriented real changes of frame preserve the upper half-plane in
$\CP^1\setminus\RP^1$. We may thus distinguish upper and lower
nonreal points globally. Conjugation pairs them.

\begin{lemma}\label{lem:generic}
The sections can be chosen so that the discriminant of singular
surfaces has a smooth stratum of real codimension two with one
upper $A_1$ point, and only finitely many exceptional parameters.
At each exceptional parameter there are either two transverse
upper $A_1$ singularities or one versally deformed upper $A_2$
singularity.
\end{lemma}
\begin{proof}
The section at infinity is smooth. In affine coordinates a singular
point of the surface over the elliptic base coordinate $t$ satisfies
\begin{equation}\label{eq:sing}
 y=0,\quad a(t)=-3x^2,\quad b(t)=2x^3,\quad xa'(t)+b'(t)=0.
\end{equation}
By \eqref{eq:hyper} the point $t$ is nonreal. We can prescribe
complex jets at distinct upper points by prescribing conjugate
jets below and using real Hermite interpolation.

For $x\ne0$ the Hessian in $(x,y)$ is nondegenerate. Splitting off
these variables leaves a holomorphic function of $t$ to which $b$
contributes additively. A zero of multiplicity $m$ gives an
$A_{m-1}$ point. At a moving $t$ this imposes $m-1$ complex
conditions. At distinct upper points the conditions add. To exclude
codimension at least three it suffices to test multiplicity four,
multiplicities three and two, and three double zeros. These require
at most twelve jet coefficients of $b$ including the conjugates,
within degree eighteen. Two different double roots in $x$ over
one $t$ are impossible for a cubic.

At $x=0$ the equations become $a=b=b'=0$. For $a'\ne0$ the
quadratic part in centred coordinates is
$y^2-a'tx-b''t^2/2$, which is nondegenerate. Varying the value
of $b$ gives the full smoothing direction. The extra condition
$a'=0$ has total complex codimension three after $t$ varies.
The incidence $x=0$ itself has codimension two, so it cannot occur
together with another upper singularity. These jet prescriptions
also fit within degrees twelve and eighteen.

Transversality for the smooth coefficient sections, applied to these
incidence strata, now gives the claim in real dimension four.
At an $A_2$ point the splitting lemma and Weierstrass preparation
give $uv=w^3+c_2w+c_3$, with $(c_2,c_3)$ smooth coordinates in
$\C^2$ on the parameter ball. At a double point of the discriminant
the two smoothing values are coordinates. These local descriptions
and compactness give finiteness of the exceptional set.
\end{proof}

\subsection{Resolving ordered roots}
For $m=2,3$ put
\[
 Z_m=\{(p_1,\ldots,p_m)\in(\R\oplus\C)^m:
          {\textstyle\sum_i}p_i=0,\ p_i\ne p_j\ (i\ne j)\}/\mathfrak S_m.
\]
Write $p_i=(\alpha_i,\beta_i)$ and call $\alpha_i$ its height.
The unordered complex coordinates determine the coefficients of
\begin{equation}\label{eq:an}
 uv=\prod_{i=1}^m(w-\beta_i).
\end{equation}
For $m=2$ this map to the smoothing parameter is
$[\alpha,\beta]\mapsto\beta^2$ on
$((\R\oplus\C)\setminus\{0\})/\{\pm1\}$.
For two disjoint nodes we take a product of these maps.

\begin{lemma}\label{lem:ordered}
Over $Z_m$ the surfaces \eqref{eq:an} admit a smooth family of
minimal resolutions. Near a pair of roots separated from a third
root, the family agrees over the original equation with the
two-root resolution obtained by dividing out the third factor.
\end{lemma}
\begin{proof}
On the ordered configuration cover choose a permutation, and work
on the open set where each earlier index $i$ and later index $j$
satisfy $\alpha_i<\alpha_j$ or $\beta_i\ne\beta_j$. These sets
cover, since roots with equal complex coordinate have distinct
heights. In a chosen order, relabelled $1,\ldots,m$, start with
the blowup of $(u,w-\beta_1)$ in the complex root family, then
pull the construction back to the height parameters.
For $m=2$ the incidence equations are
\begin{equation}\label{eq:inc}
 uA=(w-\beta_1)B,\qquad (w-\beta_2)A=vB,
 \qquad [A:B]\in\CP^1 .
\end{equation}
In the chart $B=1$ the free fibre coordinates are $u,A$, with
$w=\beta_1+uA$ and $v=(\beta_1-\beta_2)A+uA^2$.
For $A=1$ use $v,B$, with $w=\beta_2+vB$ and $u=(w-\beta_1)B$.
For three roots the first chart is again smooth, while the other
has equation $Bv=(w-\beta_2)(w-\beta_3)$. Resolve this by
\eqref{eq:inc}. These charts give submersions over the root
parameters. At a double root the exceptional curve is a projective
line, and at a triple root there are two such lines meeting once.
The residue $du\wedge dw/u$ becomes $du\wedge dA$ in the first
chart and $dB\wedge dw/B$ in the second, where the same calculation
applies recursively. Thus the resolutions are crepant and minimal.

Two admissible orders agree on the relative order of any coincident
pair. If $\beta_3$ is separated from $\beta_1,\beta_2$, set
\begin{equation}\label{eq:pair}
 X=u,\qquad Y=\frac{v}{w-\beta_3},\qquad
 z=w-\frac{\beta_1+\beta_2}{2},\qquad
 \delta=\frac{\beta_1-\beta_2}{2}.
\end{equation}
Then $XY=z^2-\delta^2$. In the blowup ideals the separated
factor is a unit. If it is removed first, the first blowup is
locally an isomorphism and the new $u$ coordinate differs by
that unit. Hence all admissible orders induce isomorphic
two-root resolutions near the pair. Away from collisions the
blowdowns are isomorphisms, and at a triple collision only one
order is allowed. This gives the comparisons on whole neighbourhoods
in the overlaps. They are unique over the dense regular locus and
satisfy the cocycle identity by continuity.

The comparison maps identify the full inverse images of the
overlaps. The glued space is Hausdorff, since points above different
parameters separate in the base and points above one parameter lie
in a common chart family. Properness of the resolution map is local
on the target and follows there from the projective incidence
constructions. Relabelling acts freely through the ordered base
and the families descend to $Z_m$.
\end{proof}

Choose small Milnor balls with transverse boundaries. Transversality
persists for sufficiently small deformation parameters, and the
resolution agrees with the original family near the boundaries.
Replacing the interiors and retaining the original complement gives
proper smooth families of compact surfaces. We perform the conjugate
construction below the real line. All changes occur away from the
real locus.

\subsection{The quadratic model along the nodal stratum}
Remove small balls around the exceptional parameters. The remaining
discriminant is an embedded surface with boundary. Along it there
is a single upper critical point. We need one family of resolutions
over a tube $U_1$ about this surface, agreeing on collars with
\eqref{eq:pair} and with the two disjoint node charts. In particular
a change of quadratic coordinates may interchange the two
resolutions over an ordered root parameter.

\begin{lemma}\label{lem:quad}
After shrinking $U_1$, the upper equation has a fibrewise holomorphic
normal form $q_T=\mu$ on a rank-three complex bundle $T$, with
$q_T$ a nondegenerate quadratic form valued in a complex line $D$.
The section $\mu$ of $D$ vanishes transversely along the discriminant.
The normal form can be prescribed on smaller cluster collars. With
$\cA=\det T\otimes D^{-1}$ there is a natural isomorphism
$\cA^2\cong D$, and the family resolves over
\begin{equation}\label{eq:tube}
 R_1=\{(s,\alpha,\beta):s\in U_1,\ \alpha\in\R,\ \beta\in\cA_s,\
             \beta^2=\mu_s,\ (\alpha,\beta)\ne(0,0)\}/\{\pm1\},
\end{equation}
where the sign acts on both $\alpha$ and $\beta$.
\end{lemma}

\begin{proof}
On the collar of an $A_2$ parameter the separated root and the
pair mean are single valued. Use \eqref{eq:pair} to prescribe
$q_T=z^2-XY$ and $\mu=\delta^2$. The analogous coordinates at a
double node are prescribed independently on its two collar pieces.
The defining-line frames include the unit removed from the equation.

Let $\mathcal M\to U_1$ be the ambient family of complex threefolds,
with defining section $F$ of a line $\mathcal E$ on $\mathcal M$.
Extend the critical section from the discriminant to a smooth section
$e$ of the ambient family, agreeing with the prescribed origins on
smaller collars. One may transport along normal disks and interpolate
in vertical coordinate charts on the larger collars. The two sections
agree on the discriminant, so this interpolation is defined on a thin
tube. Put $T=e^*T_{\mathrm{vert}}\mathcal M$ and $D=e^*\mathcal E$.

Choose local vertical holomorphic coordinates and line frames near
the graph of $e$, depending smoothly on the parameter. Combine their
flat affine and line connections by a partition of unity on $U_1$,
keeping the prescribed flat connections on the smaller collars.
The weights are constant in the vertical variables, so the resulting
connections are holomorphic in those variables. The affine exponential
gives a holomorphic germ $\Phi_s$ at $0\in T_s$. Parallel transport
along $t\mapsto\Phi_s(tu)$ identifies $D_s$ with
$\mathcal E_{\Phi_s(u)}$ by a map $\tau_{s,u}$ holomorphic in $u$.
The function
\[
 f_s(u)=\tau_{s,u}^{-1}F(\Phi_s(u))\in D_s
\]
therefore has an intrinsic vertical derivative. Its unique nearby
critical point $a_s$ varies smoothly by the implicit function theorem.
Writing $\mu_s=-f_s(a_s)$, we have
$f_s(a_s+u)=-\mu_s+q_{T,s}(u)+R_s(u)$ with $R_s=O(|u|^3)$.
Transversality of the smoothing value follows from Lemma~\ref{lem:generic}.

For completeness, suppress $s$ and set $f_t=q_T+tR$. Define
\[
 A_t(u)=\int_0^1 d^2 f_t(ru)\,dr,\qquad
 b(u)=\int_0^1 dR(ru)\,dr,\qquad
 W_t(u)=-A_t(u)^{-1}b(u).
\]
Here $A_t(u)\colon T_s\to T_s^*\otimes D_s$ is invertible near
zero. Symmetry and the identities $df_t(u)=A_t(u)u$ and
$b(u)u=R(u)$ give $df_t(W_t)=-R$. The flow identifies $f_1$
with $q_T$ and fixes the prescribed charts, where $R=0$.

Taking the determinant of the quadratic form gives
$(\det T)^2\cong D^3$, hence $\cA^2\cong D$.
Fix a frame of the model root line whose square maps to $1$
under this isomorphism, and use it in all quadratic charts.
In the matrix model put
\[
 M=\begin{pmatrix}z&-X\\Y&-z\end{pmatrix},\qquad
 -\det M=z^2-XY.
\]
For a quadratic similitude $g$ of multiplier $\nu$, set
$\lambda_g=\det(g)/\nu$. Then $\lambda_g^2=\nu$ and
$g/\lambda_g\in SO_3(\C)=PGL_2(\C)$ acts by conjugation by
some $h$. The scalar $\lambda_g$ is the transition on $\cA$.
In \eqref{eq:inc} the line spanned by $(B,A)$ is the eigenline
of $M$ for the first root in the admissible order. Consequently
the transition on height, root, matrix and eigenline is
\[
 (\alpha,\beta,M,\ell')\longmapsto
 (\alpha,\lambda_g\beta,\lambda_g hMh^{-1},h\ell').
\]
This preserves height order even when $\lambda_g=-1$. Changing the
representative of $[\alpha,\beta]$ exchanges the two labels and
the order is chosen again by the rule of Lemma~\ref{lem:ordered}.
For distinct roots the identification is the unique one over the
blowdown. Thus the formulas give a global resolution on $R_1$
without a choice of lift of the projective frames.
\end{proof}

\section{The change of parameter space}\label{sec:base}

We organize the resolutions over a finite open cover of $S$.
Let $U_0$ be the locus of smooth surfaces, $U_1$ the tube in
Lemma~\ref{lem:quad}, and $U_{2a}$ mutually disjoint balls around
the exceptional parameters, indexed by $a$. Take weighted radial
balls in $(c_2,c_3)$, with weights $2,3$, at the $A_2$ parameters.
Choose the tube to extend across collars of their boundaries.
In each $U_1\cap U_{2a}$ it is a thin normal disk bundle over
a collar of the discriminant link. Indeed, on an $A_2$ link
one root is separated from the double root, uniformly by compactness.
At a double node the two link circles have disjoint tubes, each
with just one active pair. Shrinking the tube and using inner and
outer radii gives these descriptions throughout each overlap.

Order the indices by $0<1<2a$, with the ordering of distinct
cluster balls immaterial. Set $R_0=U_0$, use \eqref{eq:tube} for
$R_1$, and let $R_{2a}$ be the preimage of $U_{2a}$ in $Z_3$ or
$Z_2\times Z_2$ as appropriate. For a nonempty ordered intersection
$U_I=\bigcap_{i\in I}U_i$ set
\[
 E_I=R_{\max I}|_{U_I},\qquad
 E^{(k)}=\coprod_{|I|=k+1}E_I .
\]
We take $E^{(k)}$ as the space of $k$-simplices. A face deleting an index other
than the maximum is inclusion. If deleting the maximum leaves $0$
as largest index, project to the base. It remains to describe
the face from a cluster to the tube, including its restriction
over $U_0$.

On the $A_2$ collar the map to $R_1$ retains the base point and
sends the near pair to
\[
 \left[\frac{\alpha_1-\alpha_2}{2},
       \frac{\beta_1-\beta_2}{2}\right]
\]
in the frame of $\cA$ specified by \eqref{eq:pair}.
Exchanging labels changes both signs. On a double-node collar
retain the active pair and forget the other height.
These maps preserve the base parameter, so on the only possible
triple intersections $U_0\cap U_1\cap U_{2a}$ both composites
to $U_0$ agree. The other face identities follow by restriction.
This defines a semisimplicial space $E_\bullet$.

Every face identifies the resolved family on its source with the
pullback of that on its target. For the face just described this
is the comparison in Lemma~\ref{lem:ordered}, using the collar
coordinates fixed in Lemma~\ref{lem:quad}. For faces landing over
$U_0$ it is blowdown. All comparisons lie over the original
Weierstrass model. Agreement on the dense regular part proves
the triangle identities on the whole family. They commute with
conjugation and preserve the extensions of the original canonical
forms. In particular a residue in coordinates \eqref{eq:pair}
uses the Jacobian $w-\beta_3$ from $v=(w-\beta_3)Y$, cancelling
the unit in the equation. Under a general Morse coordinate change
the residue retains the Jacobian and the defining-line transition.
The chart calculation after \eqref{eq:inc} proves holomorphic
extension with these factors.

\begin{proposition}\label{prop:homology}
The natural map from the fat realization $|E_\bullet|$ to $S$ is
a rational homology equivalence.
\end{proposition}
\begin{proof}
First $Z_2$ retracts to $\RP^2$, so $Z_2$ and $Z_2\times Z_2$
are rationally acyclic. The ordered centred configuration space
for $Z_3$ is $\R^6$ with three linear three-planes removed.
They meet only at the origin, and radial projection gives the
complement of three disjoint two-spheres in $S^5$. Alexander
duality gives positive-degree cohomology in degrees two and four,
of dimensions three and two. Under $\mathfrak S_3$ the ambient
orientation character is the sign, since the ambient space is
the sum of three standard representations. A transposition fixing
one collision plane fixes it pointwise. Thus the degree-two
representation is the permutation representation on the three
spheres twisted by the sign. The degree-four representation is
the reduced permutation representation twisted by the sign.
Neither has invariants. Transfer for the free action proves
rational acyclicity of $Z_3$. This argument also applies over the
small parameter balls. Scaling heights and roots together retracts
the preimage onto a sufficiently small configuration sphere with
collisions removed. Indeed the coefficients scale with their
weights, and the whole small sphere maps into the ball.

Compare $E_\bullet$ to the ordered \v Cech diagram of the cover.
For $U_1$, trivialize the root line radially along normal disks,
using its square to trivialize $D$. Transversality of $\mu$ allows
its value to serve as the normal coordinate. Over the discriminant
the replacement then retracts fibrewise to the real projective
bundle $\mathbb P_{\R}(\R\oplus\cA)$, whose fibre is rationally
acyclic. This proves that $R_1\to U_1$ is a rational homology
equivalence. The calculation for $Z_m$ gives the assertion for
each $R_{2a}\to U_{2a}$.

On every regular overlap the heights are unrestricted centred
real coordinates and form a vector bundle, since distinct complex
roots can only be permuted. On $U_1\cap U_{2a}$ the forgotten
height is a free real coordinate. For a near pair its mean is
determined by the spectator height, and for a double node the
regular pair contributes a real line bundle. The remaining
replacement is the one for the normal disk over the link collar,
already treated above. Hence the comparison is a rational homology
equivalence in each degree. The homology spectral sequence of
the realization has only columns zero through two. Comparison
therefore gives a rational homology equivalence on realizations.
A partition of unity identifies the realization of the ordered
\v Cech diagram up to homotopy with $S$.
\end{proof}

\section{The real quotient and its positive plane}\label{sec:quot}

We first work fibre by fibre. A real structure $\sigma$ on a complex
surface preserves the four-dimensional orientation. Along its fixed
surface it acts as $-1$ on the normal planes. We smooth the quotient
using an invariant metric and the normal disk coordinate $z\mapsto z^2$.
This works also for a nonorientable fixed surface, since the action
of $O(2)$ on the disks descends by doubling rotation angles and
retaining conjugation. A path of invariant metrics gives a smooth
family of quotients over the interval, so the diffeomorphism type is
independent of the choice.

\begin{lemma}\label{lem:type}
All resolved real surfaces appearing over the $E_I$ are equivariantly
diffeomorphic. Their smoothed quotients are oriented diffeomorphic
to $Q=2\CP^2\#14\opp$.
\end{lemma}
\begin{proof}
We compare smooth hyperbolic Weierstrass surfaces for
$\mathcal O(n)$ on $\CP^1$, with $n\geq1$. The open hyperbolic
region of the real coefficient space is contractible. First scale
$b$ to zero, then contract $a$ inside the convex cone of strictly
negative forms. For fixed nonreal $t$ and fixed $x$, the last
three equations of \eqref{eq:sing} impose six independent real affine
conditions. Indeed $a(t)$ is arbitrary and $b(t),b'(t)$ are
independently prescribed by interpolation at $t,\bar t$. Allowing
$t,x$ to vary adds four real parameters. The locus of singular
total surfaces therefore has real codimension at least two.
It is semialgebraic and relatively closed by properness of the
projective family. Perturbing a path transverse to a Whitney
stratification of this locus proves that the smooth hyperbolic
members form a path connected set. An invariant Ehresmann connection
along a path gives equivariant diffeomorphisms, and the normal
construction above gives diffeomorphisms of the quotients.

\smallskip
\noindent\emph{A degeneration to rational elliptic surfaces.}
We construct a smooth hyperbolic member for $n=3$ as a real fibre
sum of three degree-one members. Blow up smooth real points of the
central fibre of $\CP^1\times\Delta$ twice, the second time at a
smooth point of an end component. This gives a real family of
curves over a disk whose central fibre $C_1\cup C_2\cup C_3$ is
a chain of projective lines, each of multiplicity one. A node
has equation $uv=t$ over the disk. Through one smooth real point
on each component choose disjoint real local sections $D_i$
of the family. The line $\cL=\mathcal O(\sum_i D_i)$ has
central multidegree $(1,1,1)$ and degree three nearby.

Choose positive real quadratics $q_i\in H^0(C_i,\cL_i^2)$ with
matching values at the nodes, where $\cL_i=\cL|_{C_i}$.
In coordinates with the two nodes at zero and infinity, a form
$Au^2+Bv^2$ with $A,B>0$ prescribes any two positive endpoint
values in the squared line frames. Choose generic real sextics
$b_i\in H^0(C_i,\cL_i^6)$ vanishing at the nodes. Use coefficients
$-q_i^2,\epsilon b_i$ with $\epsilon>0$ small. They satisfy
\eqref{eq:hyper}. To see smoothness for a generic choice, for
each nonreal $t$ the equation $-q_i(t)^2=-3x^2$ allows only
finitely many $x$. The remaining two complex conditions prescribe
the value and first derivative of $b_i$. A real sextic admits
these prescriptions even after imposing the two real node values.
The incidence has positive codimension, as required. At a node
the common elliptic fibre is smooth.

The normalization sequence gives
$H^1(\bigcup_i C_i,\cL^d)=0$ for $d=2,6$, since the component
degrees are positive and the node differences can be prescribed.
Cohomology and base change extend the matched sections to the
family near zero. Average with conjugation to obtain real extensions
$q,b$ and use coefficients $-q^2,\epsilon b$.
Compactness of the central real locus preserves the strict
inequality nearby. Away from the nodes smoothness persists by
openness. Near a node the elliptic fibration is a proper submersion
over the base plumbing chart. Equivariant parallel transport
identifies it differentiably with the product of the common real
elliptic curve and the chart $uv=t$. Thus a nearby real member
is a smooth hyperbolic surface obtained by two equivariant fibre
sums.

\smallskip
\noindent\emph{The quotient of the sums.}
Each degree-one member is a rational elliptic surface. Indeed the
canonical bundle formula gives $K=-F$ for a fibre $F$ and
$R^1f_*\mathcal O=\mathcal O(-1)$ for its elliptic fibration $f$,
so its irregularity and second plurigenus vanish. Its Euler
characteristic is $12$, while the real locus is a bundle of two
circles over $\RP^1$ and has Euler characteristic zero.
Finashin's theorem \cite[Theorem 1.1.1]{FinR} identifies its
quotient with $4\opp$.

Conjugation on a real elliptic curve with two real ovals has the
form $(x,y)\mapsto(x,-y)$ in torus coordinates. The quotient of
the invariant tubular neighbourhood is
\[
 (T^2\times D^2)/\bigl((x,y,z)\sim(x,-y,\bar z)\bigr)
      \cong S^1\times D^3,
\]
using the strong inversion of the solid torus in the last two
coordinates. Hence the quotient of the fibre sum is a circle sum.
For simply connected quotients the formula of Finashin
\cite[remark following Corollary 2.6]{FinF} adds to their connected
sum one copy of $H$ or $\CP^2\#\opp$. To see the framing choice, each core circle is isotopic to a
standard circle in a ball by general position applied to a homotopy
of circles. The exterior of such a circle in a manifold $M$
is $M\#(D^2\times S^2)$, as one sees by removing $S^1\times D^3$
from $S^4=\partial(D^2\times D^3)$.
The plumbing uses the same circle coordinate on the two sides,
and the two possible normal framings give the two oriented
$S^2$-bundles over $S^2$. Each resulting quotient is again simply
connected. After two joins we have $12\opp$ and two such summands.
Using $H\#\opp\cong\CP^2\#2\opp$ gives $Q$ in either framing.

Finally, one can perturb the complex projections in each of the
local configuration spaces until they are distinct, keeping the
points of $\R\oplus\C$ distinct throughout. The resolved family
along this path is a proper equivariant submersion. This joins
each resolved surface to a smooth hyperbolic member and completes
the proof.
\end{proof}

\subsection{Canonical forms}
For a resolved surface $X$ over a parameter mapping to $s\in S$,
write $\sigma$ for conjugation and $\pi\colon X\to X/\sigma$
for the projection. Pullback identifies $H^2(X/\sigma;\R)$ with
$H^2(X;\R)^\sigma$ and multiplies the intersection pairing by two.
The first assertion follows by taking invariant cochains in an
equivariant triangulation, and the second follows from the degree.

Let $H^0(K_X)_{\R}$ denote the fixed part of the antilinear map
$\omega\mapsto\overline{\sigma^*\omega}$. Adjunction gives
\begin{equation}\label{eq:canonical}
 H^0(K_X)_{\R}\cong V_s^*\otimes\det(V_s)^* .
\end{equation}
Indeed the canonical line of $\mathbb P(V_{s,\C})$ is
$\mathcal O(-2)\otimes\det(V_{s,\C})^*$. In \eqref{eq:weier}
the relative projective canonical line contributes
$\mathcal O_{\rm proj}(-3)\otimes\cL^{-5}$, while the equation
has line $\mathcal O_{\rm proj}(3)\otimes\cL^6$. Thus the
surface canonical line is pulled back from the base canonical
line tensored with $\cL=\mathcal O(3)$. The resolution is crepant
and the elliptic fibres are connected, proving \eqref{eq:canonical}.
It also follows that $K_X=F$ for an elliptic fibre $F$ and that
$\chi(\mathcal O_X)=3$, using $R^1f_*\mathcal O_X=\mathcal O(-3)$
by relative duality.

The metric and orientation identify the right hand side of
\eqref{eq:canonical} with $V_s$. Taking the real parts of forms
gives an injective map from this real space into the invariant
cohomology. Its image is positive by the intersection pairing on
holomorphic two-forms. Denote the corresponding oriented plane on
the quotient by $P$. Since $b^+(Q)=2$, it is maximal.

\begin{lemma}\label{lem:wallavoid}
No integral class $u$ of square $-1$ on the quotient is orthogonal
to $P$.
\end{lemma}
\begin{proof}
Suppose there were such a $u$, and put $t=\pi^*u$. Then $t$ is
integral, invariant, and $t^2=-2$. It is orthogonal to the real
parts of the forms in \eqref{eq:canonical} by hypothesis and to
their imaginary parts by anti-invariance. Hence $t$ has type
$(1,1)$. The resolved surface is projective, being the minimal
resolution of a projective Weierstrass surface with rational double
points. By the integral $(1,1)$ theorem, $t$ is the Chern class
of a line bundle $A$.

Conjugation reverses the orientation of an elliptic fibre, so
$\sigma^*F=-F$ and $tF=0$. Riemann--Roch gives
\[
 \chi(A)=3+\frac{t^2-tF}{2}=2.
\]
By Serre duality either $t$ or $F-t$ is effective. Since $F$ is
nef and every horizontal curve meets it positively, such an effective
divisor is vertical. Thus $t$ is an integral combination of fibre
components. The component meeting the zero section has multiplicity
one in each fibre. Eliminating it by the fibre relation gives
\[
 t=aF+\sum_v r_v,\qquad a\in\Z,
\]
where $r_v$ is an integral combination of the components disjoint
from the section in the reducible fibre over $v$. These lattices
are mutually orthogonal and negative definite by the intersection
form of a connected fibre modulo its full fibre class. They are
even, also seen from adjunction since $K_X=F$ pairs trivially
with every component. This expression is unique in rational
cohomology by negative definiteness and $F\ne0$.

All real fibres are smooth. Thus the reducible fibres come in
nonreal conjugate pairs, and the real zero section identifies the
distinguished components in each pair. Invariance of $t$ forces
the two corresponding $r_v$ to have equal square. This gives the
contradiction
\[
 -2=t^2=2\sum_{\{v,\bar v\}}r_v^2\in4\Z. \qedhere
\]
\end{proof}

\section{From local resolutions to a smooth bundle}\label{sec:frames}

We finish the construction by passing the cohomology planes through
the change of base. Using equivariant frames lets us construct a
principal bundle without imposing a local triviality assumption
on a realization of total spaces.

\begin{proof}[Proof of Theorem~\ref{thm:geometry}]
Fix a smooth hyperbolic reference member $(X_0,\sigma_0)$ of
degree three. Write $Q_0=X_0/\sigma_0$ for its topological
quotient and put
\[
 G=\{g\in\Diff^+(X_0):g\sigma_0=\sigma_0g\},\qquad
 K=G\times SO(2).
\]
By Lemma~\ref{lem:type}, on each $E_I$ we have the principal
$G$-bundle of equivariant oriented diffeomorphisms from $X_0$
to the varying fibre. Local trivializations come from invariant
Ehresmann connections. Take its fibre product with the oriented
orthonormal frames of $V$ pulled back from $S$, giving a principal
$K$-bundle $\cF_I\to E_I$. Composition with the family comparisons
of Section~\ref{sec:base} gives equivariant face maps on frames,
and their triangle identities give a semisimplicial space
$\cF_\bullet$.

The action of $G$ on $Q_0$ by homeomorphisms induces an action
on $\Lambda=H^2(Q_0;\Z)$. In a frame, the real parts in
\eqref{eq:canonical} followed by inverse pullback under the
quotient define an injection
\[
 A\colon\R^2\longrightarrow\Lambda\otimes\R .
\]
Its image is positive and avoids the integral walls of square
$-1$ by Lemma~\ref{lem:wallavoid}. The map from the frame space to
these injections is continuous. In a smooth trivialization upstairs
one can compute its entries by integrating the smoothly varying
extended forms over a fixed homology basis, then using the fixed
isomorphism onto invariant cohomology. More explicitly, if $f$ is a surface frame, $r$ is a frame of
$V_s$, and $(g,R)\in K$, then
\[
 A(f\circ g,rR)=\bar g^* A(f,r)R,
\]
where $\bar g$ is the induced homeomorphism of $Q_0$. Since the
comparisons preserve the canonical forms, these equivariant maps
agree on faces. They give a single map on $T=|\cF_\bullet|$,
constant in the simplex coordinates.

Take a numerable universal principal bundle $EK\to BK$ and form
\[
 \widehat S=(T\times EK)/K,\qquad
 \widehat p\colon\widehat S\longrightarrow |E_\bullet|
          \longrightarrow S.
\]
The principal bundle $T\times EK\to\widehat S$ is the pullback
of $EK\to BK$ along $[t,e]\mapsto[e]$. In compactly generated
spaces, product with $EK$ and passage to orbits commute with the
fat realization. In each degree the map
$(\cF_I\times EK)/K\to E_I$ is a locally trivial bundle with
contractible fibre $EK$. Homotopy invariance of fat realization
\cite[Theorem 2.2]{ERW} gives a weak equivalence
$\widehat S\to |E_\bullet|$. By Proposition~\ref{prop:homology},
$\widehat p$ is a rational homology equivalence.

The associated $X_0$-bundle has a fibrewise involution. In the
cohomology local system of its topological quotient, the maps
$A$ give a bundle injection of $\widehat p^*V$. Indeed the
$SO(2)$-frame in $\cF_I$ is a frame of exactly the plane bundle
over the original parameter, preserved by every face. Orient the
image $P$ by this identification. Then
\[
 e(P)^2=\widehat p^*(h^2)\ne0.
\]
Choose a rational four-cycle detecting this class. By rational
oriented bordism a nonzero multiple is represented by a map from
a closed oriented smooth four-manifold $B_0$ to $\widehat S$.
Equivalently one may apply the bordism realization theorem on
a CW approximation and compose with its map to $\widehat S$.
Keep a component with nonzero pairing.

It remains to smooth the quotient family over $B_0$. The group
$K$ is a Fr\'echet Lie group. In the local chart for
$\Diff(X_0)$ given by an invariant metric exponential at the
identity, $G$ corresponds to invariant vector fields, a closed
complemented subspace by averaging. The group operations restrict
smoothly in these charts. By \cite[Theorem II.11 and Corollary
II.13]{MW} the pulled-back continuous principal $K$-bundle is
continuously isomorphic to a smooth one. This transports the plane
and its lattice conditions through the induced identification of
quotient cohomology systems.

The associated smooth $X_0$-bundle now has a smooth involution.
An invariant vertical metric identifies a neighbourhood of the
fixed surface bundle with its normal disk bundle. Apply the normal
squaring construction of Section~\ref{sec:quot} to that disk
bundle and glue it on a collar to the free quotient. The resulting
projection is a proper smooth submersion, since in both types of
charts it is locally a projection over $B_0$. Its topological
quotient map is unchanged. By Ehresmann's theorem and
Lemma~\ref{lem:type} this is a smooth oriented $Q$-bundle.
It carries the transported plane $P$ with
$\langle e(P)^2,[B_0]\rangle\ne0$ and the wall avoidance of
Lemma~\ref{lem:wallavoid}. This proves \eqref{eq:geometry}.
\end{proof}


\begin{thebibliography}{99}
\setlength{\rightskip}{0pt plus 1.8em}

\bibitem{AR}
D. Auckly and D. Ruberman,
\emph{Families of diffeomorphisms, embeddings, and positive scalar
curvature metrics via Seiberg--Witten theory}, \arx{2501.11892}.

\bibitem{BKGluing}
D. Baraglia and H. Konno,
\emph{A gluing formula for families Seiberg--Witten invariants},
Geom. Topol. \textbf{24} (2020), 1381--1456. \arx{1812.11691}.

\bibitem{BKComparison}
D. Baraglia and H. Konno,
\emph{On the Bauer--Furuta and Seiberg--Witten invariants of families
of $4$-manifolds}, J. Topol. \textbf{15} (2022), 505--586.
\arx{1903.01649}.

\bibitem{K3}
R. \.I. Baykur, R. C. Kirby and D. Ruberman (eds.),
\emph{K3: A New Problem List in Low-Dimensional Topology},
Mathematical Surveys and Monographs \textbf{295}, American
Mathematical Society, 2026, Problem 4.78, p.~255.
\href{https://doi.org/10.1090/surv/295}{doi:10.1090/surv/295}.

\bibitem{Borch}
R. E. Borcherds,
\emph{Automorphic forms with singularities on Grassmannians},
Invent. Math. \textbf{132} (1998), 491--562. \arx{alg-geom/9609022}.

\bibitem{ERW}
J. Ebert and O. Randal-Williams,
\emph{Semi-simplicial spaces}, \arx{1705.03774}.

\bibitem{FinR}
S. Finashin,
\emph{Decomposability of quotients by complex conjugation for rational
and Enriques surfaces}, Topology Appl. \textbf{79} (1997), 121--128.
\arx{dg-ga/9603004}.

\bibitem{FinF}
S. M. Finashin,
\emph{Quotients of real fibered surfaces by complex conjugation},
Algebra i Analiz \textbf{9} (1997), no.~5, 151--160,
\href{https://www.mathnet.ru/eng/aa877}{pp.~158--159}.
English translation in St. Petersburg Math. J. \textbf{9} (1998),
1017--1023.

\bibitem{FW}
J. Fu and J. Wu,
\emph{Stable rational cohomology of block diffeomorphisms in
dimension four}, \arx{2612.16159}.

\bibitem{GRWII}
S. Galatius and O. Randal-Williams,
\emph{Homological stability for moduli spaces of high dimensional
manifolds. II}, Ann. of Math. (2) \textbf{186} (2017), 127--204.
\arx{1601.00232}.

\bibitem{Konno}
H. Konno,
\emph{The homology of moduli spaces of $4$-manifolds may be infinitely
generated}, \arx{2310.18695}.

\bibitem{KL}
H. Konno and J. Lin,
\emph{Homological instability for moduli spaces of smooth
$4$-manifolds}, Geom. Topol. \textbf{30} (2026), 2993--3068.
Numbering follows \arx{2211.03043v2}.

\bibitem{Ma}
S. Ma,
\emph{Vector-valued orthogonal modular forms}, \arx{2209.10135}.

\bibitem{MW}
C. M\"uller and C. Wockel,
\emph{Equivalences of smooth and continuous principal bundles with
infinite-dimensional structure group}, \arx{math/0604142}.

\bibitem{Tomlin}
J. Tomlin,
\emph{A general connected sum formula for the families
Seiberg--Witten invariant}, \arx{2510.17141}.

\end{thebibliography}
\end{document}